\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The pi-property and the metric approximation property under renorming},
 pdfauthor={Samir Hamad},
 pdfsubject={Equivalent norms and approximation properties of Banach spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A_b}
\newcommand{\Lin}{\mathcal L}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\dist}{dist}

\title[The $\pi$-property and the metric approximation property]
{The $\pi$-property and the metric approximation property
under renorming}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{13 December 2026}


\begin{document}

\begin{abstract}
We propose a proof that there is a Banach space $X$ with the
$\pi$-property which fails the metric approximation property in
every equivalent norm. The space $X$ can be chosen to have separable
bidual, over either the real or the complex field. In particular,
$X$ has the bounded approximation property and admits no
finite-dimensional Schauder decomposition. It also follows that
$X\oplus C_p$ has no Schauder basis for any $1<p<\infty$.
\end{abstract}
\maketitle

\section{Introduction}

A Banach space $X$ has the \emph{bounded approximation property}
(BAP) if there is a uniformly bounded net $(T_\alpha)$ of finite-rank
operators on $X$ such that $T_\alpha x\to x$ for every $x\in X$.
If the $T_\alpha$ can be chosen to be contractions, then $X$ has
the \emph{metric approximation property} (MAP). In either case
the convergence is uniform on compact subsets of $X$. If $X$ is
separable one can take a sequence. If a sequence witnessing the
BAP can be chosen to consist of pairwise commuting operators, we
say that $X$ has the \emph{commuting bounded approximation
property}.

Suppose that $X$ has the BAP. Does there exist an equivalent norm
on $X$ for which $X$ has the MAP? See, for instance,
\cite[Question~4]{kz}. If $X$ admits a finite-dimensional Schauder
decomposition with partial sum projections $(P_m)$, then the answer
is affirmative. Indeed, the formula
\[
 |x|=\sup_m\|P_mx\|
\]
defines an equivalent norm on $X$ and $P_mP_k=P_{\min\{m,k\}}$
implies that each $P_m$ is a contraction in this norm.

We recall that a separable Banach space $X$ has the
\emph{$\pi$-property} if there is a uniformly bounded sequence
$(P_m)$ of finite-rank projections on $X$ such that $P_mx\to x$
for every $x\in X$. Johnson \cite[Problem~1]{j} asked whether
every such space admits a finite-dimensional Schauder decomposition.
In his formulation the ranges of the projections are increasing.
The projections in the following theorem satisfy this additional
condition.

\begin{theorem}\label{main}
There is a real Banach space $X$ with separable bidual and a
uniformly bounded sequence $(T_m)$ of finite-rank projections on
$X$ such that
\[
 T_kT_m=T_m\quad(k\ge m),\qquad \lim_m T_mx=x\quad(x\in X),
\]
and such that $X$ fails the MAP in every equivalent norm.
The same assertion holds for complex Banach spaces.
\end{theorem}

For $1<p<\infty$ let $C_p=(\bigoplus_{k=1}^\infty G_k)_{\ell_p}$,
where $(G_k)$ is a sequence of finite-dimensional spaces which is
dense in the Banach--Mazur distance in each dimension and in which
each space occurs infinitely often. Johnson conjectured that
$X\oplus C_p$ has a Schauder basis whenever $X$ is separable and
has the BAP. See the introduction of \cite{ck}.

\begin{corollary}
The space $X$ of Theorem~\ref{main} has the $\pi$-property and
admits no finite-dimensional Schauder decomposition. It fails the
commuting bounded approximation property and $X\oplus C_p$ has no
Schauder basis for any $1<p<\infty$.
\end{corollary}

\begin{proof}
The first assertion follows from the observation above. By
Casazza and Kalton \cite[Corollaries~2.5 and~3.3]{ck}, a separable
Banach space $X$ admits an equivalent norm with the MAP if and
only if it has the commuting bounded approximation property.
For each $1<p<\infty$ this in turn is equivalent to the existence
of a Schauder basis of $X\oplus C_p$.
\end{proof}

We describe briefly the idea of the proof. In
Sections~\ref{selection} and~\ref{products} we construct a
space $Z$ and, for $n\ge2$ and $0\le j\le n$, multiplicative linear
functionals $\chi_{n,j}$ on the algebra of bounded operators on $Z$
such that
\[
 n|\chi_{n,j+1}(T)-\chi_{n,j}(T)|\le\|T\|\qquad(0\le j<n).
\]
The operator $iV$ defined in Section~\ref{products} has values
$1-j/n$. The same weights occur in the construction of the
projections $T_m$ in \eqref{projections}. On the other hand, an equivalent norm with
the MAP would give a projection $R$ on $Z$ such that
$\chi_{n,0}(R)=1$ and $\chi_{n,n}(R)=0$ for every $n$. Since
$\chi_{n,j}(R)$ is either $0$ or $1$, the above
inequality would give $\|R\|\ge n$ for every $n$.

Unless otherwise indicated, all spaces in the proof are real, all
subspaces are closed and all operators are bounded and linear.
We write $\Lin(E,F)$ for the space of operators from $E$ to $F$,
$\Lin(E)=\Lin(E,E)$, and $[x_k]$ for the closed linear span of a
sequence $(x_k)$. We identify a Banach space with its canonical
image in its bidual.

\section{A necessary condition for an equivalent norm with the MAP}

We denote by $\A(E,F)$ the set of all $T\in\Lin(E,F)$ for which
there is a uniformly bounded net of finite-rank operators from $E$
to $F$ converging pointwise in norm to $T$. Clearly $\A(E,F)$ is
a linear space and composition on either side with a bounded
operator preserves this property. We have $\Id_E\in\A(E,E)$ if
and only if $E$ has the BAP.

We shall also use the fact that pointwise weak convergence gives
the same class of operators. Indeed, for $x_1,\ldots,x_k\in E$
one applies Mazur's theorem in $F^k$ to the vectors
$(T_\alpha x_1,\ldots,T_\alpha x_k)$. The resulting convex
combinations of the $T_\alpha$ have the same uniform bound.

The following observation is implicit in the first part of the proof
of Godefroy and Kalton \cite[Theorem~III.1, p.~187]{gk}. We include
the argument, using the proof of Ellis's lemma \cite[Lemma~1]{ellis}
to obtain the projection.

\begin{lemma}\label{semigroup}
Suppose that $X$ admits an equivalent norm with the MAP. Then
there are a projection $P$ on $X^{**}$ and a uniformly bounded
net $(S_\alpha)$ of finite-rank operators on $X$ such that
\[
 P|_X=\Id_X,\qquad
 S_\alpha^{**}x^{**}\longrightarrow Px^{**}
 \quad\text{in the weak$^*$ topology for every }x^{**}\in X^{**}.
\]
\end{lemma}

\begin{proof}
We first endow $X$ with the equivalent norm. Let $K$ be the
closure of the set of all $S^{**}$, where $S$ is a finite-rank
contraction on $X$, in the topology of pointwise weak$^*$
convergence on $X^{**}$. By the Banach--Alaoglu and Tychonoff
theorems $K$ is compact and its elements are linear contractions.

If $B\in K$, then $S^{**}B\in K$ for every such $S$, since
$S^{**}$ is weak$^*$ continuous. The map $A\mapsto AB$ is
continuous for fixed $B$. Hence $AB\in K$ whenever $A,B\in K$.
By the MAP the second adjoints of a net of approximating
contractions have a cluster point in $K$ which fixes $X$
pointwise. Thus the elements of $K$ fixing $X$ pointwise form a
nonempty compact subsemigroup.

By compactness and Zorn's lemma this subsemigroup contains a
minimal nonempty compact subsemigroup $M$. If $a\in M$, then
$Ma$ is a nonempty compact subsemigroup of $M$ and hence $Ma=M$.
It follows that $\{b\in M:ba=a\}$ is also a nonempty compact
subsemigroup of $M$. Consequently $a^2=a$ and we may take $P=a$.
Returning to the original norm preserves uniform boundedness and
does not change the weak$^*$ topology.
\end{proof}

\begin{proposition}\label{quotient}
Let $W,Y,Z$ be Banach spaces, with $Y$ reflexive. Suppose that
$q\in\A(W,Z)$ is onto and $i\in\Lin(Y,Z)$. Put
\[
 \rho(u,y)=qu-iy,\qquad X=\ker\rho\subset W\oplus_\infty Y,
 \qquad p(u,y)=y\quad((u,y)\in X).
\]
Suppose that $X^{**}$ can be identified isomorphically with
$W\oplus_\infty Y$ in such a way that the canonical embedding of
$X$ is the inclusion and $p^{**}$ is the second coordinate map.
If $X$ admits an equivalent norm with the MAP, there are a
projection $R$ on $Z$ and an operator $U\in\Lin(Z,Y)$ such that
\begin{equation}\label{relations}
 R-iU\in\A(Z,Z),\qquad i-Ri\in\A(Y,Z).
\end{equation}
\end{proposition}

\begin{proof}
Take $P$ and $(S_\alpha)$ as in Lemma~\ref{semigroup}. Since
$\rho$ is onto and $\Id_{X^{**}}-P$ vanishes on $\ker\rho$, the
open mapping theorem gives an operator $A\colon Z\to X^{**}$ with
\[
 \Id_{X^{**}}-P=A\rho.
\]
Write $Az=(Lz,-Uz)$. We have $A\rho A=A$, since $A\rho$ is a
projection and $\rho$ is onto. It follows that
\[
 R=\rho A=qL+iU
\]
is a projection on $Z$ and $R-iU=qL\in\A(Z,Z)$.

Let $e\colon Y\to X^{**}$ be given by $ey=(0,y)$. Then
\[
 p^{**}Pe=\Id_Y-Ui.
\]
The operators $p^{**}S_\alpha^{**}e$ have finite rank, are
uniformly bounded and converge pointwise weakly to $p^{**}Pe$.
Indeed, $p^{**}$ is weak$^*$ continuous and $Y$ is reflexive.
Thus $\Id_Y-Ui\in\A(Y,Y)$, whence
\[
 i-Ri=i(\Id_Y-Ui)-qLi\in\A(Y,Z).\qedhere
\]
\end{proof}

\section{Subspaces of the space of Gowers and Maurey}\label{selection}

Let $G$ be the real space of Gowers and Maurey \cite{gm}. We recall
the properties of $G$ that we shall use. It is reflexive and
hereditarily indecomposable, i.e., no subspace of $G$ is the
topological direct sum of two infinite-dimensional spaces. In
particular, the distance between the unit spheres of any two
infinite-dimensional subspaces of $G$ is zero. Indeed, positive
distance would imply that their sum is direct and the associated
projections are bounded.

No infinite-dimensional subspace of $G$ is isomorphic to a proper
subspace of itself \cite[Theorem~21]{gm}. Moreover, if $E$ is an
infinite-dimensional subspace of $G$, every $T\in\Lin(E)$ is of
the form
\begin{equation}\label{scalar}
 T=\lambda\Id_E+K,
\end{equation}
where $\lambda\in\R$ and $K$ is strictly singular. For the real
case see \cite[Lemma~22]{gm} and the introduction of \cite{as}.
Recall that an operator is \emph{strictly singular} if it is
bounded below on no infinite-dimensional subspace of its domain.

The space $G$ has a basis such that for every sequence
$u_1,\ldots,u_k$ of successive normalized blocks and every choice
of signs one has
\begin{equation}\label{lower}
 \norm{\sum_{\ell=1}^k\varepsilon_\ell u_\ell}
 \ge \frac{k}{\log_2(k+1)}\qquad(\varepsilon_\ell=\pm1).
\end{equation}
This follows from the lower $f$-estimate in \cite[Sections~2 and~3]{gm}.

Since a minimal space embeds into each of its infinite-dimensional
subspaces, in particular into each of its hyperplanes, $G$ has no
minimal subspace. By Ferenczi and Rosendal
\cite[Definition~3.1 and Theorem~3.13]{fr} there is a normalized
block sequence $(h_k)$ of the above basis which is a tight basis
of $H=[h_k]$. Put
\[
 H_M=[h_k:k\in M]\qquad(M\subset\N).
\]
Thus for each infinite-dimensional subspace $F$ of $H$ there are
successive nonempty finite intervals $I_1<I_2<\cdots$ of $\N$
such that
\begin{equation}\label{tight}
 F\hookrightarrow H_M
 \quad\Longrightarrow\quad
 M\cap I_\ell\ne\varnothing\quad\text{for all but finitely many }\ell.
\end{equation}
Here $\hookrightarrow$ denotes an isomorphic embedding.

For every infinite $M\subset\N$ the supremum of the types of
$H_M$ is $1$. Indeed, if $H_M$ had type $p>1$, the mean norm of
a random signed sum of $k$ distinct $h_j$, $j\in M$, would be at
most $Ck^{1/p}$, contrary to \eqref{lower}. By a theorem of
Szankowski \cite{sz}, $H_M$ contains a subspace without the
approximation property and hence without the BAP.

\begin{lemma}\label{choice}
Let $\Lambda=\{(n,j):n\ge2,\ 0\le j\le n\}$. There are
infinite-dimensional subspaces $E_a$ of $H$, $a\in\Lambda$, with
the following properties.
\begin{itemize}
\item[(i)] $E_{n,0}$ and $E_{n,n}$ fail the BAP for every $n\ge2$.
\item[(ii)] If $0<j<n$, then $E_{n,j}=H_M$ for some infinite
$M\subset\N$.
\item[(iii)] If $a\ne b$, no subspace of finite codimension in
$E_a$ embeds into $E_b$.
\end{itemize}
\end{lemma}

\begin{proof}
Let $\Omega=[\N]^\infty$ be the space of infinite subsets of $\N$
with the topology inherited from $2^\N$. It is a Polish space,
being a $G_\delta$ subset of $2^\N$. For $u=(u_k)\in H^\N$ put
$F(u)=[u_k]$. We first show that the set
\[
 \mathcal B=\{(M,u)\in\Omega\times H^\N:
       F(u)\subset H_M,\ F(u)\text{ fails the BAP}\}
\]
is Borel.

The condition $u_k\in H_M$ is Borel, as one sees by approximating
$u_k$ by finite rational linear combinations of the $h_j$, $j\in M$.
Since $H$ is separable and reflexive, we may fix a norm-dense
sequence $(f_s)$ in $H^*$. For each $u$ consider all finite sums
of operators of the form
\[
 x\longmapsto f_s(x)v,\qquad
 v\in\operatorname{span}_{\mathbb Q}\{u_k:k\in\N\}.
\]
The restrictions of these sums to $F(u)$ are norm-dense among the
finite-rank operators on $F(u)$, by the Hahn--Banach theorem. Thus
$F(u)$ has the BAP if and only if there is a positive integer $c$
such that for each $r\ge1$ some such sum $T$ satisfies
\[
 \|Tx\|\le c\|x\|\quad(x\in F(u)),\qquad
 \max_{1\le k\le r}\|Tu_k-u_k\|<1/r.
\]
For necessity choose $c$ strictly larger than a bound in the BAP.
Sufficiency follows by linearity, density and the common bound.
The first inequality need only be tested on the rational span of
the $u_k$. As all the choices of finite sums are indexed by
countably many finite lists of integers and rationals, this gives
a Borel condition on $u$.

The projection of $\mathcal B$ onto $\Omega$ is $\Omega$.
By the Jankov--von Neumann uniformization theorem we can choose
$u(M)$ with $(M,u(M))\in\mathcal B$ so that the inverse image of
every open set has the Baire property. On a comeager $G_\delta$
subset $\Omega_0$ of $\Omega$ this map is continuous. See
\cite[Theorems~8.38, 18.1 and~21.6]{k}. Write $F_M=F(u(M))$.

For $M,N\in\Omega_0$ let $M\,\mathcal R\,N$ if
$F_M\hookrightarrow H_{N\cup D}$ for some finite $D\subset\N$.
This relation is analytic. Indeed, for fixed $D$ it suffices to
ask for a sequence $(v_k)$ in $H_{N\cup D}$ and a positive integer
$c$ such that
\[
 c^{-1}\norm{\sum_k t_ku_k(M)}
 \le\norm{\sum_k t_kv_k}
 \le c\norm{\sum_k t_ku_k(M)}
\]
for every finitely supported rational sequence $(t_k)$. These
countably many Borel conditions give an embedding by continuity,
even if the $u_k(M)$ are linearly dependent.

Fix $M\in\Omega_0$ and choose intervals $(I_\ell)$ as in
\eqref{tight} for $F_M$. For each $r$ the set of all $N\in\Omega$
which miss some $I_\ell$ with $\ell\ge r$ is open and dense.
Consequently a comeager set of $N\in\Omega_0$ miss infinitely
many of these intervals. Adjoining a finite set $D$ does not
change this fact. By \eqref{tight} the section
$\{N\in\Omega_0:M\,\mathcal R\,N\}$ is meager. Since analytic
sets have the Baire property, the Kuratowski--Ulam theorem
\cite[Theorem~8.41]{k} shows that $\mathcal R$ is meager in
$\Omega_0^2$.

For $a\ne b$ the coordinate projection from $\Omega_0^\Lambda$
onto the ordered pair of coordinates $a,b$ is continuous and open.
The inverse image of $\mathcal R$ is therefore meager. By the
Baire category theorem we can choose $(M_a)_{a\in\Lambda}$ so
that $(M_a,M_b)\notin\mathcal R$ whenever $a\ne b$. We can also
require that each $\N\setminus M_a$ be infinite, since this is a
comeager condition.

Suppose that a finite-codimensional subspace of $F_{M_a}$ embeds
into $H_{M_b}$ for some $a\ne b$. Mapping a basis of a
finite-dimensional complement to distinct $h_k$, $k\notin M_b$,
extends this embedding to an embedding of $F_{M_a}$ into
$H_{M_b\cup D}$ for some finite $D$. Indeed, the added vectors
are independent modulo $H_{M_b}$ and the original range is closed.
This contradicts the choice of $M_a,M_b$.

Finally take $E_a=F_{M_a}$ if $a=(n,0)$ or $(n,n)$ and
$E_a=H_{M_a}$ otherwise. Since $F_{M_a}\subset E_a\subset H_{M_a}$,
intersecting a finite-codimensional subspace of $E_a$ with $F_{M_a}$
gives (iii).
\end{proof}

We shall use the following elementary consequences of hereditary
indecomposability. We give the details since we need to choose
vectors in several subspaces simultaneously.

\begin{lemma}\label{small}
Let $E$ be an infinite-dimensional subspace of $H$.
\begin{itemize}
\item[(i)] If $T\in\Lin(E,F)$ is not strictly singular, then $T$
is bounded below on a subspace of finite codimension in $E$.
In particular, every operator from $E_a$ to $E_b$ is strictly
singular if $a\ne b$.
\item[(ii)] Given finitely many strictly singular operators on $E$
with arbitrary ranges and $\delta>0$, there is an infinite-dimensional
subspace of $E$ on which each of their restrictions has norm less
than $\delta$.
\item[(iii)] If $L_0,\ldots,L_n$ are infinite-dimensional subspaces
of $H$, there are, for each $\delta>0$, unit vectors $x_j\in L_j$
such that $\|x_j-x_k\|<\delta$ for all $j,k$.
\end{itemize}
\end{lemma}

\begin{proof}
Suppose that an operator $T$ on $E$ with values in $F$ is bounded
below on no finite-codimensional subspace of $E$. For any $\eta>0$
we can choose a normalized basic sequence $(u_k)$ in $E$ with basis
constant at most $2$ and $\sum_k\|Tu_k\|<\eta/4$. Indeed, after
choosing $u_1,\ldots,u_k$ take a finite set of norm-one functionals
which norms their span up to a factor of $2$. Choose $u_{k+1}$ in
the common kernel of all functionals chosen up to this step, with
$\|Tu_{k+1}\|$ as small as desired. This gives the asserted bound
on the partial sum projections. Each coefficient of $u\in[u_k]$
has absolute value at most $4\|u\|$, so $\|T|_{[u_k]}\|<\eta$.

If $\|Tx\|\ge c\|x\|$ on an infinite-dimensional subspace of $E$,
applying this observation with $\eta=c/2$ contradicts the fact
that the two unit spheres have distance zero. This proves (i) by
Lemma~\ref{choice}(iii). Applying the observation successively to
the restrictions of the given operators proves (ii).

For (iii) note that the quotient maps $H\to H/L_j$ are strictly
singular. Otherwise some infinite-dimensional subspace would have
its unit sphere at positive distance from $L_j$. Apply (ii) to
their restrictions to $L_0$, with $\eta=\min\{1,\delta\}/5$ in
place of $\delta$. We obtain a unit vector $x_0\in L_0$ with
$\dist(x_0,L_j)<\eta$ for $1\le j\le n$. Normalizing vectors in
$L_j$ at distance less than $\eta$ from $x_0$ gives unit vectors
$x_j$ with $\|x_j-x_0\|<2\eta$.
\end{proof}

We use freely that strictly singular operators form an operator
ideal. The assertion about sums follows from the argument for
Lemma~\ref{small}(ii), which for strictly singular operators works
in any Banach space. The assertion about composition follows
directly from the definition.

\section{Operators on a sum of finite products}\label{products}

For $n\ge2$ put
\[
 Z_n=\prod_{j=0}^n E_{n,j},\qquad Y_n=\prod_{j=0}^{n-1} E_{n,j}.
\]
On each of these spaces we take the norm
\begin{equation}\label{product}
 \|x\|_n=\max\left\{\max_j\|x_j\|_H,\,
              n\max_j\|x_{j+1}-x_j\|_H\right\},
\end{equation}
where the second maximum is taken over all pairs of consecutive
coordinates in the product. For fixed $n$ this norm is equivalent
to the usual product norm. Hence the spaces
\[
 Z=\Big(\bigoplus_{n\ge2}Z_n\Big)_{\ell_2},\qquad
 Y=\Big(\bigoplus_{n\ge2}Y_n\Big)_{\ell_2}
\]
are separable and reflexive.

Let $V\colon Z\to Y$ omit the last coordinate of each $Z_n$ and
define $i\colon Y\to Z$ by
\begin{equation}\label{weight}
 (iy)_{n,j}=(1-j/n)y_{n,j}\quad(0\le j<n),\qquad (iy)_{n,n}=0.
\end{equation}
Then $\|V\|\le1$ and $\|i\|\le2$. Indeed, omitting the index $n$
in the coordinates, we have
\[
 n\|(iy)_{j+1}-(iy)_j\|
 \le n\|y_{j+1}-y_j\|+\|y_j\|\qquad(0\le j<n-1)
\]
and the last difference multiplied by $n$ has norm $\|y_{n-1}\|$.

For $a\in\Lambda$ denote by $J_a\colon E_a\to Z$ and
$Q_a\colon Z\to E_a$ the coordinate injection and projection,
respectively. Both are bounded for each fixed $a$. If
$T\in\Lin(Z)$ write $T_{ab}=Q_aTJ_b$. By \eqref{scalar} there is
a unique scalar $\chi_a(T)$ such that
\begin{equation}\label{diag}
 T_{aa}=\chi_a(T)\Id_{E_a}+K_a,\qquad K_a\text{ strictly singular}.
\end{equation}
Uniqueness follows since $\Id_{E_a}$ is not strictly singular.
In particular $\chi_a$ is linear and $\chi_a(\Id_Z)=1$.

\begin{proposition}\label{characters}
For every $a\in\Lambda$ the functional $\chi_a$ is multiplicative.
For every $T\in\Lin(Z)$ we have
\begin{equation}\label{variation}
 n|\chi_{n,j+1}(T)-\chi_{n,j}(T)|\le\|T\|
 \qquad(n\ge2,\ 0\le j<n).
\end{equation}
Moreover, if $a=(n,0)$ or $a=(n,n)$ and $T_{aa}\in\A(E_a,E_a)$,
then $\chi_a(T)=0$.
\end{proposition}

\begin{proof}
We first show that for every $a\in\Lambda$ the operator
\[
 L_a=(\Id_Z-J_aQ_a)TJ_a\colon E_a\longrightarrow Z
\]
is strictly singular. By Lemma~\ref{small}(i) each of its
coordinates is strictly singular. Thus the same holds for the
composition of $L_a$ with the projection onto any finite sum of
the $Z_n$.

Suppose that $\|L_ax\|\ge c\|x\|$ on an infinite-dimensional
subspace $F$ of $E_a$, where $c>0$. We can choose unit vectors
$u_k\in F$ and integers $1=m_0<m_1<\cdots$ such that, denoting
by $P_k$ the projection onto the sum of the $Z_n$ with
$m_{k-1}<n\le m_k$, we have
\[
 \|L_au_k-P_kL_au_k\|<c2^{-k-3}.
\]
Indeed, choose $u_k$ so that the part up to $m_{k-1}$ has norm
less than $c2^{-k-4}$ and then take $m_k$ so large that the
remaining tail has norm less than $c2^{-k-4}$. The vectors
$P_kL_au_k$ have disjoint supports in the $\ell_2$-sum and norms
between $c/2$ and $\|L_a\|$. For finitely supported $(t_k)$,
\[
 \norm{\sum_k t_k(L_au_k-P_kL_au_k)}
 \le (c/8)\|(t_k)\|_2.
\]
It follows that $(L_au_k)$ and hence $(u_k)$ are equivalent to the
unit vector basis of $\ell_2$. This contradicts hereditary
indecomposability. For $S\in\Lin(Z)$ we now have
\[
 (ST)_{aa}-S_{aa}T_{aa}=Q_aSL_a,
\]
which is strictly singular. This proves multiplicativity by
\eqref{diag}.

To prove \eqref{variation} fix $n$ and $0<\delta<1/n$. Within this
product write $\lambda_j=\chi_{n,j}(T)$ and $T_{kj}$ for
$T_{(n,k),(n,j)}$. For each $j$ choose an infinite-dimensional
subspace of $E_{n,j}$ on which the restrictions of
$T_{jj}-\lambda_j\Id_{E_{n,j}}$ and of all $T_{kj}$, $k\ne j$,
$0\le k\le n$, have norm less than $\delta$. By
Lemma~\ref{small}(ii) and (iii) we can choose unit vectors $x_j$
in these subspaces with $\|x_j-x_k\|<\delta$ for all $j,k$.
Let $x\in Z$ be supported on $Z_n$ with coordinates $x_j$.
By \eqref{product}, $\|x\|=1$, and
\[
 \|(Tx)_{n,j}-\lambda_jx_j\|\le(n+1)\delta
 \qquad(0\le j\le n).
\]
Consequently
\begin{align*}
 |\lambda_{j+1}-\lambda_j|
 &\le \|\lambda_{j+1}x_{j+1}-\lambda_jx_j\|
             +|\lambda_j|\delta\\
 &\le \|T\|/n+2(n+1)\delta+|\lambda_j|\delta.
\end{align*}
Letting $\delta$ tend to zero gives \eqref{variation}.

Finally, let $E=E_a$ be one of the two end spaces and suppose
that $B=T_{aa}\in\A(E,E)$ with $\chi_a(T)\ne0$. Then $B$ is
not strictly singular. By Lemma~\ref{small}(i) it is bounded
below on a subspace $F$ of finite codimension in $E$. The space
$B(F)$ has finite codimension in $E$ as well. Otherwise we could
extend $B|_F$ to an embedding of $E$ into a proper subspace of
itself by mapping a basis of a complement of $F$ to vectors
independent modulo $B(F)$. This is impossible by \cite[Theorem~21]{gm}.
Extend $(B|_F)^{-1}$ by zero on a complement of $B(F)$ to obtain
$A\in\Lin(E)$. Now $\Id_E-AB$ has finite rank. Thus
$\Id_E\in\A(E,E)$, contrary to Lemma~\ref{choice}(i).
\end{proof}

By \eqref{weight}, $\chi_{n,j}(iV)=1-j/n$. The next corollary shows
why we cannot replace $iV$ by a projection satisfying
\eqref{relations}. We include the case of two copies for use in
the complex case. For a Banach space $E$ we give $E^d$ the
maximum norm and write $i_d\colon Y^d\to Z^d$ for the operator
which acts as $i$ on each copy.

\begin{corollary}\label{obstruction}
For each positive integer $d$ there is no pair consisting of a
projection $R$ on $Z^d$ and an operator $U\colon Z^d\to Y^d$
such that
\begin{equation}\label{power-relations}
 R-i_dU\in\A(Z^d,Z^d),\qquad i_d-Ri_d\in\A(Y^d,Z^d).
\end{equation}
\end{corollary}

\begin{proof}
Suppose such $R$ and $U$ exist and write $R=(R^{rs})_{r,s=1}^d$
with $R^{rs}\in\Lin(Z)$. By Proposition~\ref{characters} the
matrices
\[
 M_{n,j}=\big(\chi_{n,j}(R^{rs})\big)_{r,s=1}^d
\]
are idempotents. We claim that $M_{n,0}=I_d$ and $M_{n,n}=0$.

Indeed, let $a=(n,0)$ and $b=(n,n)$ and denote by
$J_a^Y\colon E_a\to Y$ the corresponding coordinate injection.
Then $iJ_a^Y=J_a$ and $Q_bi=0$. Taking the $(r,s)$ entries in
the second and first relations of \eqref{power-relations},
respectively, we get
\[
 \delta_{rs}\Id_{E_a}-Q_aR^{rs}J_a\in\A(E_a,E_a),
 \qquad Q_bR^{rs}J_b\in\A(E_b,E_b).
\]
Here $\delta_{rs}$ is the Kronecker delta. The last assertion of
Proposition~\ref{characters} proves the claim.

Let $j$ be the first index for which $M_{n,j}\ne I_d$. Since
$M_{n,j}$ is idempotent it has a nonzero kernel. Using the
operator norm on $\ell_\infty^d$ and \eqref{variation} we obtain
\[
 1\le\|M_{n,j}-M_{n,j-1}\|
 \le \frac{d}{n}\max_{r,s}\|R^{rs}\|
 \le \frac{d}{n}\|R\|.
\]
This is impossible for arbitrarily large $n$.
\end{proof}

\section{The construction of the space}

Let $S_m$ be the $m$th partial sum projection of the basis
$(h_k)$ of $H$. We first consider the operator
\[
 D=\Id_Y-Vi,\qquad (Dy)_{n,j}=(j/n)y_{n,j}.
\]
For $m\ge2$ put
\[
 (W_my)_{n,j}=
 \begin{cases}
 S_m((Dy)_{n,j}) & \text{if } n\le m,\\
 0 & \text{if } n>m.
 \end{cases}
\]
The first coordinate of each $Y_n$ in $Dy$ is zero and all the
remaining coordinate spaces of $Y_n$ are invariant under $S_m$
by Lemma~\ref{choice}(ii). Thus $W_m$ is a finite-rank operator
on $Y$. Since the same $S_m$ acts on both terms of each difference
in \eqref{product}, we have
\begin{equation}\label{approx-D}
 \sup_m\|W_m\|\le\|D\|\sup_m\|S_m\|,\qquad
 W_my\longrightarrow Dy\quad(y\in Y).
\end{equation}
The convergence follows first for $y$ with finite support in the
sum of the $Y_n$ and then by density.

In each $E_{n,0}$ and $E_{n,n}$ fix a dense sequence. For $m\ge2$
let $F_m$ consist of all $z\in Z$ supported on $2\le n\le m$
such that each end coordinate belongs to the span of the first
$m$ terms of the corresponding dense sequence and
$z_{n,j}\in S_m(E_{n,j})$ for $0<j<n$. Put $F_0=F_1=\{0\}$. The $F_m$ are
increasing finite-dimensional subspaces of $Z$ with dense union. If
$C_m=VF_m$, then for $m\ge2$ we have
\begin{equation}\label{compatibility}
 W_m(Y)\subset C_m,\qquad i(C_m)\subset F_m,\qquad
 W_m|_{C_m}=D|_{C_m}.
\end{equation}

We use a variant of the $J$-sum construction of Bellenot
\cite{b}. We give the details to specify the identification of the
bidual needed in Proposition~\ref{quotient}. Let $W$ be the space
of all sequences $u=(u_k)_{k\ge0}$ with $u_k\in F_k$ for which
\begin{equation}\label{variation-norm}
 \|u\|_W=\sup_{0=k_0<k_1<\cdots<k_s}
 \left(\sum_{\ell=1}^s
       \|u_{k_\ell}-u_{k_{\ell-1}}\|_Z^2\right)^{1/2}<\infty.
\end{equation}
The supremum is taken over all finite sequences of indices as
indicated. Since $u_0=0$ we have $\sup_k\|u_k\|\le\|u\|_W$.
Completeness follows by passing to coordinatewise limits in the
finite sums in \eqref{variation-norm}. Let $J$ be the closure in
$W$ of the finitely supported sequences.

\begin{lemma}\label{james}
Every $u\in W$ converges in $Z$. The map
\[
 q\colon W\to Z,\qquad qu=\lim_k u_k,
\]
is onto, belongs to $\A(W,Z)$ and has kernel $J$. Moreover,
$J^{**}$ is isomorphic to $W$ via the coordinate maps and this
isomorphism restricts to the identity on $J$.
\end{lemma}

\begin{proof}
Let $v_m(u)$ denote the supremum in \eqref{variation-norm} with
$k_0\ge m$ in place of $k_0=0$. We have
\begin{equation}\label{tail}
 \lim_m v_m(u)=0.
\end{equation}
Otherwise we could find arbitrarily many successive disjoint
finite sequences of indices, each giving a sum of squares bounded
below by the same positive constant. Prepending $0$ and joining
these sequences contradicts \eqref{variation-norm}. Thus $(u_k)$
is Cauchy. The evaluations $u\mapsto u_m$ are finite-rank
contractions converging pointwise to $q$, so $q\in\A(W,Z)$.

Given $z\in Z$, choose $m_1<m_2<\cdots$ and $z_r\in F_{m_r}$ with
$\|z-z_r\|\le2^{-r}\|z\|$. Set $u_k=0$ for $k<m_1$ and $u_k=z_r$
for $m_r\le k<m_{r+1}$. Since $\sum_r\|z_{r+1}-z_r\|<\infty$,
we have $u\in W$ and $qu=z$.

Denote by $A_m$ the truncation after the $m$th coordinate. Then
$\|A_m\|\le\sqrt2$, since truncation can add at most one final
jump to zero in \eqref{variation-norm}. Clearly $J\subset\ker q$.
If $qu=0$, then
\[
 \|u-A_mu\|_W^2\le\sup_{k>m}\|u_k\|^2+v_m(u)^2\longrightarrow0.
\]
This proves the reverse inclusion.

We claim that the coordinate functionals span a norm-dense
subspace of $J^*$. For finitely supported $w_1,\ldots,w_r\in J$
supported on successive disjoint intervals we have
\begin{equation}\label{blocks}
 \norm{\sum_{\ell=1}^r w_\ell}_W^2
       \le5\sum_{\ell=1}^r\|w_\ell\|_W^2.
\end{equation}
Indeed, for each fixed partition the differences within the
$\ell$th interval contribute at most $\|w_\ell\|_W^2$. For the
remaining differences use $\|a-b\|^2\le2\|a\|^2+2\|b\|^2$ and
observe that the partition enters and leaves each interval at
most once.

If $\|f-fA_m\|$ does not tend to zero for some $f\in J^*$, there
are arbitrarily large $m$ and unit vectors $u\in J$ such that
$f((\Id_J-A_m)u)$ is bounded below by a fixed positive number.
The vectors $(\Id_J-A_m)u$ have norm at most $1+\sqrt2$ and can
be approximated by their finite truncations. Choosing $m$ beyond
the preceding support at each step and normalizing, we obtain
successive unit vectors $w_\ell$ of finite support with
$f(w_\ell)\ge\varepsilon>0$. By \eqref{blocks} this gives
$r\varepsilon\le\|f\|\sqrt{5r}$ for every $r$, a contradiction.
Since each $fA_m$ is a finite sum of coordinate functionals, the
claim follows.

Write $e_k\colon J\to F_k$ for evaluation at $k$. For
$\xi\in J^{**}$ set $u_k=e_k^{**}\xi\in F_k$. The map
$\xi\mapsto(u_k)$ is one-to-one by the claim. Each difference
map associated with a fixed partition in \eqref{variation-norm}
is a contraction from $J$ into the finite-dimensional space
$(\bigoplus_{\ell=1}^s F_{k_\ell})_{\ell_2}$. Passing to its
second adjoint gives $\|u\|_W\le\|\xi\|$. Conversely, for $u\in W$
the elements $A_mu\in J$ have norm at most $\sqrt2\|u\|_W$ and
their values on each coordinate functional are eventually
constant. By the claim they converge weak$^*$ in $J^{**}$ to
an element with coordinates $u_k$. This proves the asserted
identification.
\end{proof}

We now put
\begin{equation}\label{space}
 X=\{(u,y)\in W\oplus_\infty Y:qu=iy\}.
\end{equation}
This is a closed subspace of $W\oplus_\infty Y$. Since $q$ is
onto, the map $p\colon X\to Y$, $p(u,y)=y$, is onto and has kernel
$J\oplus\{0\}$.

\begin{lemma}\label{bidual}
The space $X$ has separable bidual. There is an isomorphism of
$X^{**}$ onto $W\oplus_\infty Y$ under which the canonical copy
of $X$ is given by \eqref{space} and $p^{**}$ is the second
coordinate map.
\end{lemma}

\begin{proof}
Using Lemma~\ref{james} we regard $u\in W$ as a functional on
$J^*$. Define $\Phi\colon J^*\oplus_1Y^*\to X^*$ by
\[
 \Phi(f,g)(u,y)=u(f)+g(y).
\]
This is a bounded operator. Given $x^*\in X^*$, let $f$ be its
restriction to $J\oplus\{0\}$, identified with $J$. Then
$x^*-\Phi(f,0)$ vanishes on $\ker p$ and hence factors through $p$
as $g\circ p$ for a unique $g\in Y^*$. This gives both surjectivity
and injectivity of $\Phi$. By the open mapping theorem $\Phi$ is
an isomorphism.

Since $Y$ is reflexive, the adjoint $\Phi^*$, followed by the
identification of Lemma~\ref{james} in the first coordinate, gives
the desired isomorphism. By the formula for $\Phi$ this
isomorphism sends the canonical image of $(u,y)$ to $(u,y)$, and
$\Phi(0,g)=p^*g$ gives the assertion about $p^{**}$. Finally $W$
is separable since $J$ and $W/J\simeq Z$ are separable. Hence
$X^{**}$ is separable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $m\ge2$ and $(u,y)\in X$ put
\begin{equation}\label{projections}
 \begin{split}
 r_m&=Vu_m+W_my,\\
 u^{(m)}&=(u_0,\ldots,u_{m-1},ir_m,ir_m,\ldots),\\
 T_m(u,y)&=(u^{(m)},r_m).
 \end{split}
\end{equation}
We have $r_m\in C_m$ and $ir_m\in F_m$ by \eqref{compatibility}.
Thus $u^{(m)}\in W$ and $qu^{(m)}=ir_m$. In particular $T_m$
maps $X$ into $X$ and its range is finite-dimensional. Since
$u^{(m)}$ is the sum of $A_{m-1}u$ and a sequence with a single
jump from $0$ to $ir_m$, we have
\[
 \|r_m\|\le\|V\|\,\|u\|_W+\|W_m\|\,\|y\|,\qquad
 \|u^{(m)}\|_W\le\sqrt2\|u\|_W+\|i\|\,\|r_m\|.
\]
It follows from \eqref{approx-D} that $\sup_m\|T_m\|<\infty$.

If $k\ge m$, then $r_m\in C_m\subset C_k$. The second coordinate
of $T_kT_m(u,y)$ is therefore
\[
 Vu^{(m)}_k+W_kr_m=Vir_m+Dr_m=r_m.
\]
The first coordinate is unchanged as well, since $u^{(m)}$ is
constant from $m$ onwards. Hence $T_kT_m=T_m$ for $k\ge m$.
In particular $T_m$ is a projection.

By \eqref{approx-D} and \eqref{space},
\[
 r_m\longrightarrow Vqu+Dy=Viy+Dy=y.
\]
Moreover,
\[
 \|u-u^{(m)}\|_W^2
 \le \sup_{k\ge m}\|u_k-ir_m\|^2+v_m(u)^2\longrightarrow0
\]
by \eqref{tail} and $u_k\to iy$. This proves that $T_mx\to x$
for all $x\in X$.

If $X$ had the MAP in an equivalent norm, Lemmas~\ref{james}
and~\ref{bidual} would allow us to apply
Proposition~\ref{quotient}. This would give a projection $R$ on
$Z$ and an operator $U\colon Z\to Y$ satisfying \eqref{relations},
contrary to Corollary~\ref{obstruction} with $d=1$.

The same argument applies to $X\oplus_\infty X$. Indeed, take
two copies of $W,Y,Z$ and let $q,i,p$ act coordinatewise.
The resulting map $q\oplus q$ belongs to $\A(W^2,Z^2)$ by taking
two copies of the evaluation maps. The identification in
Lemma~\ref{bidual} holds on the two copies as well. Thus an
equivalent norm with the MAP on $X\oplus_\infty X$ would give
\eqref{power-relations} with $d=2$, again contradicting
Corollary~\ref{obstruction}.

Finally, consider the complexification $X_{\C}$ with norm
\[
 \|x+\mathrm i y\|=\sup_{\theta\in\R}
                 \|x\cos\theta-y\sin\theta\|.
\]
Its underlying real space is isomorphic to $X\oplus_\infty X$,
since the norm lies between $\max\{\|x\|,\|y\|\}$ and twice this
quantity. In particular its bidual is separable. The complex
linear extensions of the $T_m$ have the same norms as the $T_m$,
satisfy the same projection identities and converge pointwise to
the identity. Every finite-rank complex linear contraction is also
a finite-rank real linear contraction. An equivalent complex norm
with the MAP would therefore give an equivalent real norm with
the MAP on $X\oplus_\infty X$. This completes the proof.
\end{proof}

\section*{Acknowledgments}

The original draft was generated exclusively by ChatGPT, referred
to by the author as GPT-Astra 6.3, in response to a request to
solve the renorming problem stated in \cite[Question~4]{kz}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}